%% file: main.tex
\documentclass[12pt,reqno]{amsart}
\usepackage[a4paper,margin=2.5cm,top=2.5cm,bottom=2.5cm,centering,headheight=3ex,headsep=4ex,vcentering]{geometry}

\usepackage{amssymb,amsfonts,amsmath,amsthm,booktabs}
\usepackage{orcidlink}

\usepackage{microtype}
\usepackage{mlmodern}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\poch}{(q;q)_\infty}
\newcommand{\podf}{\operatorname{pod}}

\title[A truncated theta-type series with triangular weights]
{A truncated theta-type series with triangular weights}

\author[M. P. Saikia]{Manjil P. Saikia\,\orcidlink{0000-0002-2997-6731}}
\address[M. P. Saikia]{Mathematical and Physical Sciences division, School of Arts \& Sciences, Ahmedabad University, Navrangpura, Ahmedabad 380009, Gujarat, India}
\email{manjil.saikia@ahduni.edu.in}


\begin{document}

\begin{abstract}
Merca (2026) recently introduced the two-block odd partition function $a(n)$, proved that
its generating function factors as $A(q)=P(q)S(q)$, where $P(q)$ is the generating function of
partitions whose odd parts are distinct and whose even parts are unrestricted and $S(q)$ is a theta-type series with triangular-number
weights, and conjectured that for $N\equiv1,2\pmod 4$ the truncation $P(q)S_N(q)$ of this
product has nonnegative coefficients, positive from $q^{3}$ onward. We prove the conjecture in the
stronger form $P(q)S_N(q)-A(q)\in\NN[[q]]$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Recently Merca \cite{Merca} defined the \emph{two-block odd partition function} $a(n)$ as the signed
number of partitions of $n$ into exactly two distinct part sizes, each occurring an odd number
of times: $a(n)$ counts the representations $n=(2r_1+1)x+(2r_2+1)y$ with $1\le x<y$, with sign
$(-1)^{r_1+r_2}$. Its generating function is the double Lambert series
\begin{equation}\label{eq:A}
  A(q):=\sum_{n\ge1}a(n)q^{n}=\sum_{1\le n_1<n_2}\frac{q^{n_1}}{1+q^{2n_1}}\,\frac{q^{n_2}}{1+q^{2n_2}}.
\end{equation}

We set some notations first. Throughout, $q$ is a formal variable, $(a;q)_\infty=\prod_{i\ge0}(1-aq^{i})$, and
$\NN[[q]]$ denotes the set of formal power series with nonnegative integer coefficients. For a
series $X(q)=\sum_n x(n)q^{n}$ we write $[q^{n}]X=x(n)$, and for two series we write $X\ge Y$
if $X-Y\in\NN[[q]]$. We write $T_j=j(j+1)/2$ for the triangular numbers. Let $\chi_4$ be the
nontrivial character modulo $4$, $\lambda(n)=\sum_{d\mid n}\chi_4(d)$, $\sigma(n)=\sum_{d\mid n}d$,
with $\sigma(x)=0$ if $x\notin\ZZ_{>0}$.

Among other things, Merca \cite{Merca} proved the following results.
\begin{theorem}[{\cite[Theorem 1.1 and Corollary 1.2]{Merca}}]\label{thm:merca-a}
For every $n\ge1$,
\begin{equation}\label{eq:aformula}
  a(n)=\frac{\sigma(n)-\lambda(n)}{4}-\frac{\sigma(n/2)}{2}+\sigma(n/4).
\end{equation}
Consequently $a(n)\ge0$ for all $n\ge1$, with equality if and only if $n\in\{1,2\}$.
\end{theorem}

\begin{theorem}[{\cite[Theorem 1.3]{Merca}}]\label{thm:merca-fact}
Let
\begin{equation}\label{eq:P}
  P(q):=\sum_{n\ge0}\podf(n)q^{n}=\frac{(-q;q^{2})_\infty}{(q^{2};q^{2})_\infty}
  =\frac{(q^{2};q^{4})_\infty}{(q;q)_\infty}
\end{equation}
be the generating function of the partitions in which odd parts are distinct and even parts are
unrestricted, and let
\begin{equation}\label{eq:S}
  S(q):=\sum_{r\ge1}(-1)^{T_{r-1}}\,T_{\lceil r/2\rceil}\,q^{T_{r+1}}
  = q^{3}-q^{6}-3q^{10}+3q^{15}+6q^{21}-6q^{28}-10q^{36}+10q^{45}+\cdots.
\end{equation}
Then $A(q)=P(q)S(q)$.
\end{theorem}

For $N\ge1$ let $S_N(q)$ be the $N$-th partial sum of \eqref{eq:S} and let
\begin{equation}\label{eq:FN}
  F_N(q):=P(q)\,S_N(q)=\frac{(q^{2};q^{4})_\infty}{(q;q)_\infty}
  \sum_{r=1}^{N}(-1)^{T_{r-1}}\,T_{\lceil r/2\rceil}\,q^{T_{r+1}}.
\end{equation}
Since $A=PS\in\NN[[q]]$ by Theorem~\ref{thm:merca-a}, it is natural to ask whether the
truncations $F_N$ are nonnegative as well. This is what Merca conjectured.

\begin{conjecture}\label{conj:Merca}\cite{Merca}
If $N\equiv1,2\pmod4$, then $F_N(q)$ has
nonnegative coefficients. Moreover, for all $n\ge3$
the coefficient of $q^{n}$ in $F_N(q)$ is positive.
\end{conjecture}
\noindent Our goal here is to prove this conjecture\footnote{We note that Jha \cite{Jha} has also announced a different proof of Conjecture \ref{conj:Merca}. The techniques used in Jha seems to be different from those used in the present work.}.

We write $R_N:=S-S_N$ for the tail of the series \eqref{eq:S}, so that
\begin{equation}\label{eq:reduction}
  F_N(q)=P(q)S_N(q)=A(q)-P(q)R_N(q).
\end{equation}
The main result of this note is that the second term is itself a series with nonpositive
coefficients whenever $N\equiv1,2\pmod 4$. This is the exact analogue of the phenomenon behind the
truncated pentagonal number theorem of Andrews and Merca \cite{AM12}, where the tail of the pentagonal series
divided by $\poch$ has coefficients of constant sign.

\begin{theorem}\label{thm:main}
Let $N\equiv1, 2\pmod4$. Then
\[
  -P(q)R_N(q)\in\NN[[q]],\qquad\text{equivalently}\qquad P(q)S_N(q)-A(q)\in\NN[[q]].
\]
In particular Conjecture \ref{conj:Merca} holds, that is, we have $F_N(q)\in\NN[[q]]$, and the coefficients of $q^{0},q^{1},q^{2}$ in
$F_N$ vanish, and $[q^{n}]F_N\ge a(n)>0$ for every $n\ge3$.
\end{theorem}

Theorem~\ref{thm:main} is a consequence of two results which we state below, where the tail is divided by a
finite product rather than by $P(q)^{-1}$. Both of these results are proved by the method of
\cite{SS26}: explicit quasi-polynomial estimates for the number of partitions into a fixed
finite set of parts, an exact evaluation of the resulting alternating polynomial sums, and a
case analysis whose finitely many polynomial inequalities are certified by computer algebra. This method has been applied successfully to several open problems in the recent years: see for example the work of Zhou \cite{Zhou2024}, Yao
\cite{Yao2024}, Chen and Yao \cite{ChenYao2025} and Liu \cite{Liu2024} for a sampler of this.

\begin{theorem}\label{thm:N1}
Let $k\ge0$ be even and $N=2k+1$ (that is, $N\equiv1\pmod4$). Then
\[
  \frac{-R_N(q)}{(1-q)(1-q^{3})(1-q^{5})}\in\NN[[q]].
\]
\end{theorem}

\begin{theorem}\label{thm:N2}
Let $k\ge0$ be even and $N=2k+2$ (that is, $N\equiv2\pmod4$). Then
\[
  \frac{-R_N(q)}{(1-q)(1-q^{3})(1-q^{4})(1-q^{5})(1-q^{7})}\in\NN[[q]].
\]
\end{theorem}

The rest of the paper is organized as follows: Section~\ref{sec:prelim} rewrites $S$, its truncations and its tails in a convenient paired form,
records the elementary factorisation of $P(q)$ that we need, and proves the reduction of
Theorem~\ref{thm:main} to Theorems~\ref{thm:N1} and~\ref{thm:N2}.
Section~\ref{sec:tools} collects all the necessary tools that we need: quasi-polynomials for partitions
into the parts of $\{1,3,5\}$ and of $\{1,3,4,5,7\}$, an exact summation formula for alternating
sums of polynomials, and two elementary positivity criteria for polynomials on an interval.
Sections~\ref{sec:N1} and~\ref{sec:N2} prove Theorems~\ref{thm:N1} and~\ref{thm:N2} respectively.
The explicit polynomials needed in Section~\ref{sec:N1} are displayed there; those needed in
Section~\ref{sec:N2} are given in Appendix~\ref{app:N2}.

\section{Preliminary Results and a Reduction}\label{sec:prelim}

We use the following notation throughout. For $m\ge1$ put
\begin{equation}\label{eq:ab}
  a_m:=m(2m+1)=T_{2m},\qquad b_m:=(m+1)(2m+1)=T_{2m+1},
\end{equation}
so that
\begin{equation}\label{eq:gaps}
  b_m-a_m=2m+1,\qquad a_{m+1}-b_m=2m+2,\qquad a_{m+1}-a_m=4m+3,
\end{equation}
and $a_1<b_1<a_2<b_2<\cdots$.

We have the following easy to prove lemmas.

\begin{lemma}\label{lem:pairing}
We have
\begin{equation}\label{eq:Spaired}
  S(q)=\sum_{m\ge1}(-1)^{m-1}\,T_m\,\bigl(q^{a_m}-q^{b_m}\bigr),
\end{equation}
and, for every even $k\ge0$,
\begin{align}
  -R_{2k+1}&=T_{k+1}q^{b_{k+1}}+\sum_{m\ge k+2}(-1)^{m}T_m\bigl(q^{a_m}-q^{b_m}\bigr),\label{eq:tail1}\\
  -R_{2k+2}&=\sum_{m\ge k+2}(-1)^{m}T_m\bigl(q^{a_m}-q^{b_m}\bigr)=-R_{2k+1}-T_{k+1}q^{b_{k+1}}.\label{eq:tail2}
\end{align}
\end{lemma}

\begin{proof}
Pair the terms $r=2m-1$ and $r=2m$ in \eqref{eq:S}. For $r=2m-1$ we have
$T_{r-1}=(m-1)(2m-1)\equiv m-1\pmod2$ and $T_{r+1}=T_{2m}=a_m$, and for $r=2m$ we have
$T_{r-1}=m(2m-1)\equiv m\pmod2$ and $T_{r+1}=T_{2m+1}=b_m$; in both cases
$T_{\lceil r/2\rceil}=T_m$. This gives \eqref{eq:Spaired}. 

Removing the first $2k+1$,
respectively $2k+2$, terms of \eqref{eq:S} from \eqref{eq:Spaired} gives the tail formulas
\eqref{eq:tail1} and \eqref{eq:tail2}.%, the sign $(-1)^{k}=1$ of the term $r=2k+2$ being
%accounted for by the parity of $k$.
\end{proof}

\begin{lemma}\label{lem:P}
Let $D:=\{m\ge1:\ m\ \text{odd}\}\cup\{m\ge1:\ 4\mid m\}$. Then
\begin{equation}\label{eq:Pprod}
  P(q)=\prod_{m\in D}\frac{1}{1-q^{m}}.
\end{equation}
\end{lemma}

\begin{proof}
In $P(q)=\dfrac{(q^{2};q^{2})_\infty}{(q;q)_\infty(q^{4};q^{4})_\infty}$ the factors
$(1-q^{m})$ with $m$ even in $(q;q)_\infty$ cancel against $(q^{2};q^{2})_\infty$, and what
remains in the denominator is $\prod_{m\ \text{odd}}(1-q^{m})\prod_{4\mid m}(1-q^{m})$.
\end{proof}

We now reduce proving Theorem~\ref{thm:main} to proving Theorems~\ref{thm:N1} and~\ref{thm:N2}.

\begin{proof}[Proof of Theorem~\ref{thm:main}, assuming Theorems~\ref{thm:N1} and~\ref{thm:N2}]
Let $S\subset D$ be a finite set. By Lemma~\ref{lem:P},
\begin{equation}\label{eq:Psplit}
  P(q)\prod_{s\in S}(1-q^{s})=\prod_{m\in D\setminus S}\frac{1}{1-q^{m}}\in\NN[[q]],
\end{equation}
and hence
\[
  -P(q)R_N(q)=\Bigl(P(q)\prod_{s\in S}(1-q^{s})\Bigr)\cdot\frac{-R_N(q)}{\prod_{s\in S}(1-q^{s})}\in\NN[[q]]
\]
whenever the second factor lies in $\NN[[q]]$. 

For $N\equiv1\pmod4$ this is
Theorem~\ref{thm:N1} with $S=\{1,3,5\}\subset D$, and for $N\equiv2\pmod4$ it is
Theorem~\ref{thm:N2} with $S=\{1,3,4,5,7\}\subset D$ (note that $4\in D$). This proves
$-P(q)R_N(q)\in\NN[[q]]$, that is, $P(q)S_N(q)-A(q)\in\NN[[q]]$ by \eqref{eq:reduction}.

The remaining assertions follow: $[q^{n}]F_N\ge a(n)$ for all $n$, which is positive for
$n\ge3$ by Theorem~\ref{thm:merca-a}, and $[q^{n}]F_N=0$ for $n\le2$ because $S_N$ has no term
of degree less than $3$.
\end{proof}

Results such as Theorem \ref{thm:main} comes with some partition theoretic linear inequalities as easy corollaries. We mention the one associated with Theorem \ref{thm:main} giving us linear inequalities for $\podf(n)$ below.

\begin{corollary}\label{cor:pod}
For every even $k\ge0$ and every $n\ge1$,
\begin{align*}
  \sum_{m=1}^{k}(-1)^{m-1}T_m\bigl(\podf(n-a_m)-\podf(n-b_m)\bigr)+T_{k+1}\podf(n-a_{k+1})&\ \ge\ a(n),\\
  \sum_{m=1}^{k+1}(-1)^{m-1}T_m\bigl(\podf(n-a_m)-\podf(n-b_m)\bigr)&\ \ge\ a(n),
\end{align*}
where $\podf(x)=0$ for $x<0$.
\end{corollary}

\begin{proof}
These are the coefficient inequalities $[q^{n}](PS_N)\ge a(n)$ for $N=2k+1$ and $N=2k+2$,
where $S_N$ is written out using the paired form \eqref{eq:Spaired} of $S$.
\end{proof}

\section{The Toolkit}\label{sec:tools}

In this section, we collect results which are essential for the proofs of Theorems \ref{thm:N1} and \ref{thm:N2}.

For a finite set $S$ of positive integers let $\alpha_S(n)$ denote the number of partitions of
$n$ into parts belonging to $S$, with $\alpha_S(n)=0$ for $n<0$, so that
$\sum_{n\ge0}\alpha_S(n)q^{n}=\prod_{s\in S}(1-q^{s})^{-1}$. We need two instances of $S$ for our results.

\begin{lemma}[{\cite[Lemma 2.1]{SS26}}]\label{lem:o3}
Let $o_3(n):=\alpha_{\{1,3,5\}}(n)$ and $Q(x):=(2x+9)^{2}/120$. Then for all $n\ge0$
\begin{equation}\label{eq:o3}
  o_3(n)=Q(n)+\varepsilon(n),\qquad -\frac{49}{120}\le\varepsilon(n)\le\frac{39}{120}=\frac{13}{40},
\end{equation}
where $\varepsilon$ is periodic with period $15$.
\end{lemma}

The next lemma is a particular instance of what Liu has observed \cite[Eq. (3.7)]{Liu2024}. The proof is similar to other such results in the literature, so we only sketch the essential parts here.

\begin{lemma}\label{lem:alpha5}
Let $\alpha(n):=\alpha_{\{1,3,4,5,7\}}(n)$ and
\begin{equation}\label{eq:P4}
  P_4(x):=\frac{x^{4}}{10080}+\frac{x^{3}}{252}+\frac{55x^{2}}{1008}+\frac{25x}{84}+\frac{157091}{302400}.
\end{equation}
Then for all $n\ge0$
\begin{equation}\label{eq:alpha5}
  \alpha(n)=P_4(n)+\eta(n),\qquad
  \eta_{\min}:=-\frac{110771}{302400}\le\eta(n)\le\frac{145309}{302400}=:\eta_{\max},
\end{equation}
where $\eta$ is periodic with period $420$, and both bounds are attained. We put
\[E:=\eta_{\max}-\eta_{\min}=\frac{256080}{302400}=\frac{1067}{1260}.\]
\end{lemma}

\begin{proof}
The parts $1,3,4,5,7$ are pairwise coprime, so the five-part case of the classical
quasi-polynomial theorem of P\'olya and Szeg\H{o} \cite[Part~I, Problem~27.1]{PS} applies, in
the explicit form given by Liu \cite[Eq.~(3.7)]{Liu2024} and Liu and Liao
\cite[Lemma~3.2]{LiuLiao2025}. For the parts $1,3,4,5,7$ it reads
\[
  \alpha(n)=\frac{n^{4}+40n^{3}+550n^{2}+3000n}{10080}+t(n),\qquad t(n+420)=t(n),
\]
so that \eqref{eq:alpha5} holds with $\eta(n):=t(n)-\frac{157091}{302400}$, which is periodic
with period $420$. Its extreme values can therefore be read off from one period, exactly as in
the proofs of \cite[Lemmas~2.2, 3.1 and 3.2]{ChenYao2025}: evaluating
$\eta(n)=\alpha(n)-P_4(n)$ for $0\le n\le419$ gives
\begin{align*}
  \max_{n}\eta(n)&=\eta(0)=1-\frac{157091}{302400}=\frac{145309}{302400},\\
  \min_{n}\eta(n)&=\eta(2)=1-\frac{8536}{10080}-\frac{157091}{302400}=-\frac{110771}{302400},
\end{align*}
where we used $\alpha(0)=\alpha(2)=1$.
\end{proof}

We need the following fact about polynomials over $\mathbb{Q}$.
\begin{lemma}\label{lem:altsum}
Let $f$ be a polynomial in $m$,
then there exists a unique polynomial $g$ of the same degree with
\begin{equation}\label{eq:gdef}
  g(m)+g(m+1)=f(m),
\end{equation}
and for all integers $A\le B$, we have
\begin{equation}\label{eq:altsum}
  \sum_{m=A}^{B}(-1)^{m}f(m)=(-1)^{A}g(A)+(-1)^{B}g(B+1).
\end{equation}
\end{lemma}

\begin{proof}
The linear map $g\mapsto g(m)+g(m+1)$ on polynomials of degree $\le d$ is injective (its
leading coefficient is $2$ times that of $g$), hence bijective, which gives existence and
uniqueness. For \eqref{eq:altsum},
\begin{align*}
  \sum_{m=A}^{B}(-1)^{m}\bigl(g(m)+g(m+1)\bigr)
  &=\sum_{m=A}^{B}(-1)^{m}g(m)-\sum_{m=A+1}^{B+1}(-1)^{m}g(m)\\
  &=(-1)^{A}g(A)-(-1)^{B+1}g(B+1).\qedhere
\end{align*}
\end{proof}

We shall also use the following elementary identity:
\begin{equation}\label{eq:sumT}
  \sum_{m=A}^{B}T_m=\binom{B+2}{3}-\binom{A+1}{3}.
\end{equation}

\begin{lemma}\label{lem:interval}
Let $\varphi(u)=A_2u^{2}+A_1u+A_0$ with $A_2>0$, and let $L>0$. If
\[
  \varphi(0)\ge0,\qquad \varphi(L)\ge0,\qquad A_0-A_2L^{2}\ge0,
\]
then $\varphi(u)\ge0$ for all $u\in[0,L]$. The same conclusion holds if $\varphi(0)\ge0$ and
$A_1\ge0$.
\end{lemma}

\begin{proof}
Put $u^{*}:=-A_1/(2A_2)$. Completing the square gives us
\[
  \varphi(u)=A_2\,(u-u^{*})^{2}+\varphi(u^{*}),\qquad
  \varphi(u^{*})=A_0-\frac{A_1^{2}}{4A_2},
\]
so $\varphi$ is decreasing on $(-\infty,u^{*}]$ and increasing on $[u^{*},\infty)$. We
distinguish three cases according to the position of $u^{*}$.

\emph{Case $u^{*}\le0$.} Then $\varphi$ is increasing on $[0,L]$, so
$\varphi(u)\ge\varphi(0)\ge0$ for $u\in[0,L]$.

\emph{Case $u^{*}\ge L$.} Then $\varphi$ is decreasing on $[0,L]$, so
$\varphi(u)\ge\varphi(L)\ge0$ for $u\in[0,L]$.

\emph{Case $0<u^{*}<L$.} Then the minimum of $\varphi$ on $[0,L]$ is the global minimum
$\varphi(u^{*})$. Since $A_2>0$ and $0<u^{*}<L$, we have $|A_1|=2A_2u^{*}<2A_2L$, hence
$A_1^{2}/(4A_2)<A_2L^{2}$ and
\[
  \varphi(u)\ \ge\ \varphi(u^{*})=A_0-\frac{A_1^{2}}{4A_2}\ >\ A_0-A_2L^{2}\ \ge\ 0
  \qquad(u\in[0,L]).
\]

This proves the first assertion.

For the second, note that $A_1\ge0$ is equivalent to
$u^{*}\le0$, so we are in the first case and $\varphi(u)\ge\varphi(0)\ge0$ for all $u\ge0$.
\end{proof}

\begin{lemma}\label{lem:bernstein}
Let $p(u)=\sum_{j=0}^{d}c_ju^{j}$ be a polynomial of degree at most $d$ and let $L>0$. Define
\begin{equation}\label{eq:bern}
  \beta_i:=\sum_{j=0}^{i}\frac{\binom{i}{j}}{\binom{d}{j}}\,c_jL^{j}\qquad(0\le i\le d).
\end{equation}
Then \[p(Lx)=\sum_{i=0}^{d}\beta_i\binom{d}{i}x^{i}(1-x)^{d-i},\] and consequently
$\beta_0,\dots,\beta_d\ge0$ implies $p(u)\ge0$ for all $u\in[0,L]$.
\end{lemma}

\begin{proof}
We have
\begin{align*}
   x^{j}&=x^{j}(x+(1-x))^{d-j}\\
   &=\sum_{i=j}^{d}\binom{d-j}{i-j}x^{i}(1-x)^{d-i}
\\&=\sum_{i=j}^{d}\frac{\binom{i}{j}}{\binom{d}{j}}\binom{d}{i}x^{i}(1-x)^{d-i},
\end{align*}
where in the last step, we used
$\binom{d-j}{i-j}\binom{d}{j}=\binom{d}{i}\binom{i}{j}$. Multiplying the $j$-th identity by $c_jL^{j}$ and summing over $0\le j\le d$, the left-hand
side becomes $p(Lx)$, while on the right-hand side the coefficient of
$\binom{d}{i}x^{i}(1-x)^{d-i}$ is $\sum_{j\le i}\binom{i}{j}\binom{d}{j}^{-1}c_jL^{j}=\beta_i$;
this proves, for all real $x$, we have \[p(Lx)=\sum_{i=0}^{d}\beta_i\binom{d}{i}x^{i}(1-x)^{d-i}.\]

Now let $u\in[0,L]$ and put $x=u/L\in[0,1]$. Then $x\ge0$ and $1-x\ge0$, so each
$\binom{d}{i}x^{i}(1-x)^{d-i}$ is nonnegative, and if $\beta_0,\dots,\beta_d\ge0$ then
$p(u)=p(Lx)\ge0$.
\end{proof}

\section{Proof of Theorem~\ref{thm:N1}: the case $N\equiv1\pmod4$}\label{sec:N1}

Throughout this section, $k\ge0$ is an even integer and $N=2k+1$. By \eqref{eq:tail1} and
Lemma~\ref{lem:o3}, we can write
\begin{equation}\label{eq:bkgf}
  \frac{-R_N(q)}{(1-q)(1-q^{3})(1-q^{5})}=\sum_{n\ge0}b_k(n)\,q^{n},
\end{equation}
where
\begin{equation}\label{eq:bk}
  b_k(n):=T_{k+1}\,o_3(n-b_{k+1})+\sum_{m\ge k+2}(-1)^{m}T_m\bigl(o_3(n-a_m)-o_3(n-b_m)\bigr),
\end{equation}
with the convention $o_3(x)=0$ for $x<0$. Thus, to prove Theorem~\ref{thm:N1}, it suffices to
show that $b_k(n)\ge0$ for all integers $n\ge0$. Note that, since $o_3$ is nondecreasing, the
$m$-th summand in \eqref{eq:bk} is nonnegative for even $m$ and nonpositive for odd $m$.

For $m_0\ge k+2$ we define the partial sums
\begin{equation}\label{eq:Bpartial}
  B(n,k,m_0):=T_{k+1}\,o_3(n-b_{k+1})+\sum_{m=k+2}^{m_0-1}(-1)^{m}T_m\bigl(o_3(n-a_m)-o_3(n-b_m)\bigr),
\end{equation}
so that $B(n,k,k+2)=T_{k+1}o_3(n-b_{k+1})$. The following lemma, which is the analogue of
\cite[Lemma 2.2]{SS26} and of \cite[Lemma 2.3]{ChenYao2025}, gives a polynomial lower bound for
these partial sums.

\begin{lemma}\label{lem:Bbound}
Let $k\ge0$ be even, $m_0\ge k+2$ and $n\ge b_{m_0-1}$ be integers. Then
\begin{equation}\label{eq:Bbound}
  B(n,k,m_0)\ \ge\ \Phi(n,k,m_0):=\Phi_0(n,k)+(m_0^{3}-m_0)\Bigl((-1)^{m_0}\,\frac{2m_0^{2}-n-8}{30}-\frac{11}{90}\Bigr),
\end{equation}
where
\begin{multline}\label{eq:Phi0}
  \Phi_0(n,k):=\frac{(k+1)(k+2)}{60}\,n^{2}
  -\Bigl(\frac{k^{4}}{15}+\frac{2k^{3}}{5}+\frac{41k^{2}}{60}+\frac{k}{4}-\frac1{10}\Bigr)n\\
  +\frac{k^{6}}{15}+\frac{3k^{5}}{5}+\frac{107k^{4}}{60}+\frac{82k^{3}}{45}+\frac{7k^{2}}{60}-\frac{k}{18}+\frac25 .
\end{multline}
\end{lemma}

\begin{proof}
Since $n\ge b_{m_0-1}$, all the arguments of $o_3$ in \eqref{eq:Bpartial} are nonnegative, so we
may use Lemma~\ref{lem:o3} for each of them. By \eqref{eq:o3}, for all $x,y\ge0$ we have
$o_3(x)\ge Q(x)-\frac{49}{120}$ and $o_3(x)-o_3(y)\ge Q(x)-Q(y)-\frac{49}{120}-\frac{39}{120}
=Q(x)-Q(y)-\frac{11}{15}$, and the same with the roles of $x$ and $y$ interchanged. Hence
\begin{align}
  B(n,k,m_0)&\ge T_{k+1}\Bigl(Q(n-b_{k+1})-\frac{49}{120}\Bigr)\notag\\
  &\quad+\sum_{m=k+2}^{m_0-1}\Bigl((-1)^{m}T_m\bigl(Q(n-a_m)-Q(n-b_m)\bigr)-\frac{11}{15}T_m\Bigr).\label{eq:Bstep1}
\end{align}

A short computation using \eqref{eq:ab} gives
\[
  Q(n-a_m)-Q(n-b_m)=\frac{(b_m-a_m)\bigl(2n-a_m-b_m+9\bigr)}{30}
  =\frac{(2m+1)\bigl(n-2m^{2}-2m+4\bigr)}{15},
\]
so that $T_m\bigl(Q(n-a_m)-Q(n-b_m)\bigr)=\dfrac{f(m)}{30}$ with
\[
  f(m):=m(m+1)(2m+1)\bigl(n-2m^{2}-2m+4\bigr).
\]
One checks directly that the polynomial $g(m):=-(m^{3}-m)(2m^{2}-n-8)$ satisfies
$g(m)+g(m+1)=f(m)$. Therefore, by Lemma~\ref{lem:altsum} (recall that $k+2$ is even) and by
\eqref{eq:sumT}, we have
\[
  \sum_{m=k+2}^{m_0-1}(-1)^{m}f(m)=g(k+2)+(-1)^{m_0-1}g(m_0),
  \]
  and
  \[
  \sum_{m=k+2}^{m_0-1}T_m=\binom{m_0+1}{3}-\binom{k+3}{3}.
\]
Substituting these into \eqref{eq:Bstep1}, we obtain
\begin{align*}
  B(n,k,m_0)&\ge\frac{T_{k+1}\bigl((2(n-b_{k+1})+9)^{2}-49\bigr)}{120}
  +\frac{g(k+2)-(-1)^{m_0}g(m_0)}{30}\\
  &\quad-\frac{11}{15}\Bigl(\binom{m_0+1}{3}-\binom{k+3}{3}\Bigr)\\
  &=\Phi_0(n,k)+(-1)^{m_0}\,\frac{(m_0^{3}-m_0)(2m_0^{2}-n-8)}{30}-\frac{11}{90}\,(m_0^{3}-m_0),
\end{align*}
where $\Phi_0(n,k)$ collects all the terms which do not involve $m_0$, namely
\[\Phi_0(n,k)=\frac{T_{k+1}((2(n-b_{k+1})+9)^{2}-49)}{120}+\frac{g(k+2)}{30}+\frac{11}{15}\binom{k+3}{3}.\]
Expanding this expression gives \eqref{eq:Phi0} which proves the lemma.
\end{proof}

We are now ready to prove Theorem~\ref{thm:N1}. The argument follows the pattern of
\cite[Lemma 2.4]{SS26} and \cite[Section 2.1]{ChenYao2025}: we locate $n$ in one of the
intervals $[a_M,a_{M+1})$, $M\ge k+2$, which partition $\{n:\,n\ge a_{k+2}\}$, and in each of
four cases we bound $b_k(n)$ from below by an explicit polynomial using Lemma~\ref{lem:Bbound}
and Lemma~\ref{lem:o3}. The resulting polynomials are quadratic in the position of $n$ inside
the interval, and their nonnegativity is established by Lemma~\ref{lem:interval} after
expanding them in the variables $\kappa,s\ge0$ defined by
\begin{equation}\label{eq:subst}
  k=2\kappa,\qquad
  M=\begin{cases}2\kappa+2+s,&M\ \text{even},\\ 2\kappa+3+s,&M\ \text{odd}.\end{cases}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:N1}]
We show that $b_k(n)\ge0$ for all $n\ge0$. If $n<b_{k+1}$, then $b_k(n)=0$, and if
$b_{k+1}\le n<a_{k+2}$, then $b_k(n)=T_{k+1}o_3(n-b_{k+1})\ge0$ by \eqref{eq:bk}. So let
$n\ge a_{k+2}$. Since $a_{k+2}<a_{k+3}<\cdots$, there exists a unique integer $M\ge k+2$ such
that
\[
  a_M\le n\le a_{M+1}-1=a_M+4M+2,
\]
and we put $t:=n-a_M$, so that $0\le t\le4M+2$. By \eqref{eq:bk} and \eqref{eq:Bpartial},
all the terms with $m\ge M+1$ vanish, and
\begin{equation}\label{eq:bk-split}
  b_k(n)=\begin{cases}
   B(n,k,M)+(-1)^{M}T_M\,o_3(t), & 0\le t\le 2M\ \ (\text{i.e.\ } a_M\le n<b_M),\\[1mm]
   B(n,k,M+1), & 2M+1\le t\le 4M+2\ \ (\text{i.e.\ } b_M\le n<a_{M+1}),
  \end{cases}
\end{equation}
because $o_3(n-b_M)=0$ in the first range. Note that $n\ge a_M\ge b_{M-1}+2M$ and, in the
second range, $n\ge b_M$, so Lemma~\ref{lem:Bbound} is applicable to $B(n,k,M)$ and to
$B(n,k,M+1)$ respectively. 

We now consider four cases.

\medskip\noindent\textbf{Case 1.} $a_M\le n\le b_M-1$ and $M$ is even. 

Write $M=2\kappa+2+s$ as
in \eqref{eq:subst}. By \eqref{eq:bk-split}, Lemma~\ref{lem:Bbound} and \eqref{eq:o3},
\begin{align*}
  b_k(n)&=B(n,k,M)+T_M\,o_3(t)
  \ \ge\ \Phi(n,k,M)+T_M\Bigl(Q(t)-\frac{49}{120}\Bigr)
  \ =:\ A_2t^{2}+A_1t+A_0,
\end{align*}
where, after substituting $n=a_M+t$ and \eqref{eq:subst},
\begin{align}
  60\,A_2&=8\kappa^{2}+4\kappa s+16\kappa+s^{2}+5s+8,\notag\\
  60\,A_1&=64 \kappa^{3} s + 32 \kappa^{3} + 16 \kappa^{2} s^{2} + 144 \kappa^{2} s + 152 \kappa^{2} + 12 \kappa s^{2} + 128 \kappa s  \notag\\
  &\quad + 208 \kappa - 2 s^{3} + 5 s^{2} + 59 s + 88,\label{eq:c1A1}\\
  90\,A_0&=384 \kappa^{4} s^{2} + 576 \kappa^{4} s + 96 \kappa^{4} + 192 \kappa^{3} s^{3} + 1584 \kappa^{3} s^{2} + 2520 \kappa^{3} s  \notag\\
  &\quad + 552 \kappa^{3} + 24 \kappa^{2} s^{4} + 504 \kappa^{2} s^{3} + 2394 \kappa^{2} s^{2} + 3450 \kappa^{2} s + 1068 \kappa^{2}  \notag\\
  &\quad + 36 \kappa s^{4} + 396 \kappa s^{3} + 1293 \kappa s^{2} + 1671 \kappa s + 864 \kappa + 9 s^{4} + 49 s^{3}  \notag\\
  &\quad + 114 s^{2} + 212 s + 252.\notag
\end{align}
Clearly $A_2>0$ and $A_0\ge0$. We apply Lemma~\ref{lem:interval} on the interval
$[0,L]$ with $L=2M=4\kappa+2s+4$. The value at $t=L$ is
\begin{align*}
  90\,(A_2L^{2}+A_1L+A_0)&=384 \kappa^{4} s^{2} + 960 \kappa^{4} s + 480 \kappa^{4} + 192 \kappa^{3} s^{3} + 1872 \kappa^{3} s^{2} + 4152 \kappa^{3} s  \\
  &\quad + 2424 \kappa^{3} + 24 \kappa^{2} s^{4} + 552 \kappa^{2} s^{3} + 3162 \kappa^{2} s^{2} + 6426 \kappa^{2} s + 4380 \kappa^{2}  \\
  &\quad + 36 \kappa s^{4} + 468 \kappa s^{3} + 2139 \kappa s^{2} + 4329 \kappa s + 3408 \kappa + 9 s^{4} + 106 s^{3}  \\
  &\quad + 513 s^{2} + 1142 s + 972\ \ge0,
\end{align*}
and
\begin{align}
  90\,(A_0-A_2L^{2})&=384 \kappa^{4} s^{2} + 576 \kappa^{4} s - 96 \kappa^{4} + 192 \kappa^{3} s^{3} + 1584 \kappa^{3} s^{2} + 2232 \kappa^{3} s  \notag\\
  &\quad - 216 \kappa^{3} + 24 \kappa^{2} s^{4} + 504 \kappa^{2} s^{3} + 2226 \kappa^{2} s^{2} + 2562 \kappa^{2} s - 84 \kappa^{2}  \notag\\
  &\quad + 36 \kappa s^{4} + 348 \kappa s^{3} + 933 \kappa s^{2} + 759 \kappa s + 96 \kappa + 3 s^{4} - 5 s^{3} - 78 s^{2}  \notag\\
  &\quad - 100 s + 60.\label{eq:c1gap}
\end{align}
We distinguish three sub-cases.
\begin{itemize}
\item If $s=0$, then by \eqref{eq:c1A1} $A_1=\frac{2}{15}(\kappa+1)^{2}(4\kappa+11)>0$, and
  the last assertion of Lemma~\ref{lem:interval} gives $b_k(n)\ge A_0\ge0$.
\item If $\kappa\ge1$ and $s\ge1$, we replace $\kappa$ by $\kappa+1$ and $s$ by $s+1$ in
  \eqref{eq:c1gap}; the resulting polynomial in $\kappa,s\ge0$ has only nonnegative
  coefficients, so $A_0-A_2L^{2}\ge0$ and Lemma~\ref{lem:interval} gives $b_k(n)\ge0$.
\item If $\kappa=0$ and $s\ge1$, then $60A_1=-2s^{3}+5s^{2}+59s+88$, which is positive for
  $1\le s\le7$ (its value at $s=7$ is $60$), so again $b_k(n)\ge A_0\ge0$ for these $s$.
  For $s\ge8$, \eqref{eq:c1gap} reduces to $3s^{4}-5s^{3}-78s^{2}-100s+60$, and replacing $s$
  by $s+8$ gives $3s^{4}+91s^{3}+954s^{2}+3836s+3996>0$; hence $A_0-A_2L^{2}\ge0$ and
  Lemma~\ref{lem:interval} applies.
\end{itemize}
Thus $b_k(n)\ge0$ in Case 1.

\medskip\noindent\textbf{Case 2.} $a_M\le n\le b_M-1$ and $M$ is odd. 

Write $M=2\kappa+3+s$ as
in \eqref{eq:subst}. By \eqref{eq:bk-split}, Lemma~\ref{lem:Bbound} and \eqref{eq:o3},
\[
  b_k(n)=B(n,k,M)-T_M\,o_3(t)\ \ge\ \Phi(n,k,M)-T_M\Bigl(Q(t)+\frac{39}{120}\Bigr)=:\psi(t).
\]
Here $\psi$ is a quadratic polynomial in $t$ with leading coefficient
$-\frac{1}{60}(4\kappa s+8\kappa+s^{2}+7s+10)<0$, so $\psi$ is concave and
$\psi(t)\ge\min\{\psi(0),\psi(2M)\}$ for $0\le t\le 2M$. Now
\begin{align*}
  90\,\psi(0)&=384 \kappa^{4} s^{2} + 1344 \kappa^{4} s + 1152 \kappa^{4} + 192 \kappa^{3} s^{3} + 2160 \kappa^{3} s^{2}  \\
  &\quad + 6456 \kappa^{3} s + 5808 \kappa^{3} + 24 \kappa^{2} s^{4} + 600 \kappa^{2} s^{3} + 4194 \kappa^{2} s^{2}  \\
  &\quad + 11286 \kappa^{2} s + 10212 \kappa^{2} + 36 \kappa s^{4} + 588 \kappa s^{3} + 3417 \kappa s^{2} + 8361 \kappa s  \\
  &\quad + 7182 \kappa + 15 s^{4} + 205 s^{3} + 1008 s^{2} + 2084 s + 1536,\\
  90\,\psi(2M)&=384 \kappa^{4} s^{2} + 1728 \kappa^{4} s + 1920 \kappa^{4} + 192 \kappa^{3} s^{3} + 2448 \kappa^{3} s^{2}  \\
  &\quad + 8664 \kappa^{3} s + 9072 \kappa^{3} + 24 \kappa^{2} s^{4} + 648 \kappa^{2} s^{3} + 5106 \kappa^{2} s^{2}  \\
  &\quad + 15150 \kappa^{2} s + 14676 \kappa^{2} + 36 \kappa s^{4} + 660 \kappa s^{3} + 4083 \kappa s^{2} + 10287 \kappa s  \\
  &\quad + 8946 \kappa + 15 s^{4} + 196 s^{3} + 918 s^{2} + 1805 s + 1266,
\end{align*}
both of which are clearly positive. Thus $b_k(n)\ge0$ in Case 2.

\medskip\noindent\textbf{Case 3.} $b_M\le n\le a_{M+1}-1$ and $M$ is even. 

Write
$M=2\kappa+2+s$ and $t=2M+1+u$, so that $0\le u\le 2M+1$. By \eqref{eq:bk-split} and
Lemma~\ref{lem:Bbound} (applied with $m_0=M+1$, which is odd),
\begin{align*}
  90\,b_k(n)&\ge90\,\Phi(n,k,M+1)\\
  &=384 \kappa^{4} s^{2} + 960 \kappa^{4} s + 480 \kappa^{4} + 192 \kappa^{3} s^{3} + 1872 \kappa^{3} s^{2} + 96 \kappa^{3} s u  \\
  &\quad + 4248 \kappa^{3} s + 144 \kappa^{3} u + 2568 \kappa^{3} + 24 \kappa^{2} s^{4} + 552 \kappa^{2} s^{3} + 24 \kappa^{2} s^{2} u  \\
  &\quad + 3186 \kappa^{2} s^{2} + 312 \kappa^{2} s u + 6738 \kappa^{2} s + 6 \kappa^{2} u^{2} + 486 \kappa^{2} u + 4728 \kappa^{2}  \\
  &\quad + 36 \kappa s^{4} + 468 \kappa s^{3} + 54 \kappa s^{2} u + 2193 \kappa s^{2} + 354 \kappa s u + 4551 \kappa s  \\
  &\quad + 9 \kappa u^{2} + 513 \kappa u + 3582 \kappa + 9 s^{4} + 3 s^{3} u + 109 s^{3} + 39 s^{2} u + 519 s^{2}  \\
  &\quad + 144 s u + 1121 s + 3 u^{2} + 171 u + 942,
\end{align*}
which is clearly positive for all $\kappa,s,u\ge0$. Thus $b_k(n)\ge0$ in Case 3.

\medskip\noindent\textbf{Case 4.} $b_M\le n\le a_{M+1}-1$ and $M$ is odd. 

Write
$M=2\kappa+3+s$ and $t=2M+1+u$ with $0\le u\le L:=2M+1=4\kappa+2s+7$. By
\eqref{eq:bk-split} and Lemma~\ref{lem:Bbound} (applied with $m_0=M+1$, which is even),
\[
  b_k(n)\ \ge\ \Phi(n,k,M+1)=:A_2u^{2}+A_1u+A_0,
\]
where
\begin{align*}
  30\,A_2&=(\kappa+1)(2\kappa+1),\\
  30\,A_1&=32 \kappa^{3} s + 64 \kappa^{3} + 8 \kappa^{2} s^{2} + 96 \kappa^{2} s + 178 \kappa^{2} + 6 \kappa s^{2} + 58 \kappa s + 119 \kappa - s^{3}  \\
  &\quad - 8 s^{2} - 17 s - 1,\\
  90\,A_0&=384 \kappa^{4} s^{2} + 1728 \kappa^{4} s + 1920 \kappa^{4} + 192 \kappa^{3} s^{3} + 2448 \kappa^{3} s^{2}  \\
  &\quad + 8760 \kappa^{3} s + 9264 \kappa^{3} + 24 \kappa^{2} s^{4} + 648 \kappa^{2} s^{3} + 5130 \kappa^{2} s^{2}  \\
  &\quad + 15438 \kappa^{2} s + 15204 \kappa^{2} + 36 \kappa s^{4} + 660 \kappa s^{3} + 4101 \kappa s^{2} + 10461 \kappa s  \\
  &\quad + 9294 \kappa + 15 s^{4} + 193 s^{3} + 894 s^{2} + 1754 s + 1260.
\end{align*}
Note that $A_1$ may be negative (for $\kappa=0$ it equals $-(s^{3}+8s^{2}+17s+1)/30$), so the
minimum of this quadratic over the real line need not be nonnegative, and we use
Lemma~\ref{lem:interval} instead. We have $A_2>0$, $A_0>0$,
\begin{align*}
  90\,(A_2L^{2}+A_1L+A_0)&=384 \kappa^{4} s^{2} + 2112 \kappa^{4} s + 2784 \kappa^{4} + 192 \kappa^{3} s^{3} + 2736 \kappa^{3} s^{2}  \\
  &\quad + 11064 \kappa^{3} s + 13224 \kappa^{3} + 24 \kappa^{2} s^{4} + 696 \kappa^{2} s^{3} + 5970 \kappa^{2} s^{2}  \\
  &\quad + 19530 \kappa^{2} s + 21216 \kappa^{2} + 36 \kappa s^{4} + 684 \kappa s^{3} + 4515 \kappa s^{2} + 12489 \kappa s  \\
  &\quad + 12390 \kappa + 9 s^{4} + 124 s^{3} + 636 s^{2} + 1475 s + 1386>0,
\end{align*}
and
\begin{align*}
  90\,(A_0-A_2L^{2})&=384 \kappa^{4} s^{2} + 1728 \kappa^{4} s + 1824 \kappa^{4} + 192 \kappa^{3} s^{3} + 2448 \kappa^{3} s^{2}  \\
  &\quad + 8664 \kappa^{3} s + 8784 \kappa^{3} + 24 \kappa^{2} s^{4} + 648 \kappa^{2} s^{3} + 5106 \kappa^{2} s^{2}  \\
  &\quad + 15126 \kappa^{2} s + 14358 \kappa^{2} + 36 \kappa s^{4} + 660 \kappa s^{3} + 4065 \kappa s^{2} + 10161 \kappa s  \\
  &\quad + 8685 \kappa + 15 s^{4} + 193 s^{3} + 882 s^{2} + 1670 s + 1113>0.
\end{align*}
By Lemma~\ref{lem:interval}, $b_k(n)\ge0$ for $0\le u\le L$, which is Case 4.

\medskip
We have shown that $b_k(n)\ge0$ for all $n\ge0$, and Theorem~\ref{thm:N1} now follows from
\eqref{eq:bkgf}.
\end{proof}

\section{Proof of Theorem~\ref{thm:N2}: the case $N\equiv2\pmod4$}\label{sec:N2}

Throughout this section, $k\ge0$ is an even integer, $N=2k+2$, and
$\alpha=\alpha_{\{1,3,4,5,7\}}$ is as in Lemma~\ref{lem:alpha5}. By \eqref{eq:tail2},
\begin{equation}\label{eq:ckgf}
  \frac{-R_N(q)}{(1-q)(1-q^{3})(1-q^{4})(1-q^{5})(1-q^{7})}=\sum_{n\ge0}c_k(n)\,q^{n},
\end{equation}
where
\begin{equation}\label{eq:ck}
  c_k(n):=\sum_{m\ge k+2}(-1)^{m}T_m\bigl(\alpha(n-a_m)-\alpha(n-b_m)\bigr),
\end{equation}
with $\alpha(x)=0$ for $x<0$, and it suffices to show that $c_k(n)\ge0$ for all $n\ge0$. The
proof runs parallel to that of Theorem~\ref{thm:N1}, with Lemma~\ref{lem:alpha5} in place of
Lemma~\ref{lem:o3}: there is no leading term, the main terms are now of degree $4$ in $n$,
and the final positivity check uses Lemma~\ref{lem:bernstein} instead of
Lemma~\ref{lem:interval}.

For $m_0\ge k+2$ let
\begin{equation}\label{eq:Cpartial}
  C(n,k,m_0):=\sum_{m=k+2}^{m_0-1}(-1)^{m}T_m\bigl(\alpha(n-a_m)-\alpha(n-b_m)\bigr),
\end{equation}
an empty sum when $m_0=k+2$. Recall $E=\eta_{\max}-\eta_{\min}=\frac{1067}{1260}$ from
Lemma~\ref{lem:alpha5}.

\begin{lemma}\label{lem:Cbound}
Let $k\ge0$ be even, $m_0\ge k+2$ and $n\ge b_{m_0-1}$ be integers. Then
\begin{equation}\label{eq:Cbound}
  C(n,k,m_0)\ \ge\ \Phi_2(n,k,m_0):=\Phi_{2,0}(n,k)
  +(m_0^{3}-m_0)\Bigl((-1)^{m_0}\,\frac{W(m_0,n)}{20160}-\frac{1067}{7560}\Bigr),
\end{equation}
where
\begin{multline}\label{eq:W}
  W(m,n):=32m^{6}-48m^{4}n-736m^{4}+24m^{2}n^{2}+692m^{2}n+5322m^{2}\\
  -4n^{3}-162n^{2}-2272n-11725
\end{multline}
and
\begin{align}
  \Phi_{2,0}(n,k)&:=\Bigl(\frac{k^{3}}{5040}+\frac{k^{2}}{840}+\frac{11k}{5040}+\frac{1}{840}\Bigr)n^{3}\notag\\
  &\quad-\Bigl(\frac{k^{5}}{840}+\frac{k^{4}}{84}+\frac{43k^{3}}{1120}+\frac{67k^{2}}{1680}-\frac{5k}{672}-\frac{11}{560}\Bigr)n^{2}\notag\\
  &\quad+\Bigl(\frac{k^{7}}{420}+\frac{k^{6}}{30}+\frac{823k^{5}}{5040}+\frac{151k^{4}}{504}+\frac{61k^{3}}{5040}-\frac{229k^{2}}{504}-\frac{55k}{252}+\frac{17}{210}\Bigr)n\notag\\
  &\quad-\frac{k^{9}}{630}-\frac{k^{8}}{35}-\frac{4k^{7}}{21}-\frac{8k^{6}}{15}-\frac{3029k^{5}}{10080}+\frac{6359k^{4}}{5040}\notag\\
  &\quad+\frac{106861k^{3}}{60480}+\frac{559k^{2}}{3360}+\frac{29501k}{60480}+\frac{9031}{10080}.\label{eq:Phi20}
\end{align}
\end{lemma}

\begin{proof}
As in the proof of Lemma~\ref{lem:Bbound}, all arguments of $\alpha$ are nonnegative, and
\eqref{eq:alpha5} gives $\pm\bigl(\alpha(x)-\alpha(y)\bigr)\ge\pm\bigl(P_4(x)-P_4(y)\bigr)-E$
for $x,y\ge0$. Hence
\[
  C(n,k,m_0)\ge\sum_{m=k+2}^{m_0-1}\bigl((-1)^{m}f_2(m)-E\,T_m\bigr),\]
  and\[
  f_2(m):=T_m\bigl(P_4(n-a_m)-P_4(n-b_m)\bigr).
\]
Here $f_2$ is a polynomial of degree $9$ in $m$ (and of degree $3$ in $n$, the terms in
$n^{4}$ cancelling), and one verifies that the polynomial
\[
  g_2(m):=-\frac{(m^{3}-m)\,W(m,n)}{20160}
\]
satisfies $g_2(m)+g_2(m+1)=f_2(m)$. By Lemma~\ref{lem:altsum} and \eqref{eq:sumT},
\begin{align*}
  C(n,k,m_0)&\ge g_2(k+2)+(-1)^{m_0-1}g_2(m_0)-E\Bigl(\binom{m_0+1}{3}-\binom{k+3}{3}\Bigr)\\
  &=\Phi_{2,0}(n,k)+(-1)^{m_0}\frac{(m_0^{3}-m_0)W(m_0,n)}{20160}-\frac{1067}{7560}(m_0^{3}-m_0),
\end{align*}
where $\Phi_{2,0}(n,k)=g_2(k+2)+E\binom{k+3}{3}$ collects the terms free of $m_0$; expanding
gives \eqref{eq:Phi20}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:N2}]
If $n<a_{k+2}$, then $c_k(n)=0$. For $n\ge a_{k+2}$ let $M\ge k+2$ be the unique integer with
$a_M\le n\le a_{M+1}-1$ and put $t:=n-a_M\in[0,4M+2]$. Exactly as in \eqref{eq:bk-split},
\begin{equation}\label{eq:ck-split}
  c_k(n)=\begin{cases}
   C(n,k,M)+(-1)^{M}T_M\,\alpha(t), & 0\le t\le 2M,\\[1mm]
   C(n,k,M+1), & 2M+1\le t\le 4M+2,
  \end{cases}
\end{equation}
and Lemma~\ref{lem:Cbound} applies to the partial sums occurring here. 

We use the substitution
\eqref{eq:subst} and again consider four cases; in each case we obtain, from
\eqref{eq:ck-split}, Lemma~\ref{lem:Cbound} and \eqref{eq:alpha5}, a lower bound
$c_k(n)\ge p(u)$ by a polynomial $p$ of degree at most $4$ in a variable $u\in[0,L]$, whose
coefficients are polynomials in $\kappa$ and $s$:
\begin{itemize}
\item \textbf{Case 1.} $a_M\le n<b_M$, $M=2\kappa+2+s$ even: $u=t$, $L=2M$, and
  $p(u)=\Phi_2(a_M+u,k,M)+T_M\bigl(P_4(u)+\eta_{\min}\bigr)$.
\item \textbf{Case 2.} $a_M\le n<b_M$, $M=2\kappa+3+s$ odd: $u=t$, $L=2M$, and
  $p(u)=\Phi_2(a_M+u,k,M)-T_M\bigl(P_4(u)+\eta_{\max}\bigr)$.
\item \textbf{Case 3.} $b_M\le n<a_{M+1}$, $M=2\kappa+2+s$ even: $u=t-2M-1$, $L=2M+1$, and
  $p(u)=\Phi_2(b_M+u,k,M+1)$.
\item \textbf{Case 4.} $b_M\le n<a_{M+1}$, $M=2\kappa+3+s$ odd: $u=t-2M-1$, $L=2M+1$, and
  $p(u)=\Phi_2(b_M+u,k,M+1)$.
\end{itemize}
(In Cases 1 and 2 we used $T_M\alpha(t)\ge T_M(P_4(t)+\eta_{\min})$ and
$-T_M\alpha(t)\ge-T_M(P_4(t)+\eta_{\max})$ respectively.) In each case we compute the five
coefficients $\beta_0,\dots,\beta_4$ of $p$ on $[0,L]$ according to
\eqref{eq:bern} with $d=4$; they are polynomials in $(\kappa,s)$ and are listed in
Appendix~\ref{app:N2}. 

One finds:
\begin{itemize}
\item In Cases 2, 3 and 4, all five $\beta_i$ have nonnegative coefficients as polynomials in
  $\kappa$ and $s$, hence $\beta_i\ge0$ for all $\kappa,s\ge0$, and Lemma~\ref{lem:bernstein}
  gives $c_k(n)\ge p(u)\ge0$.
\item In Case 1, all five $\beta_i$ have nonnegative coefficients after replacing $s$ by
  $s+1$, hence $c_k(n)\ge0$ whenever $s\ge1$. If $s=0$, then $M=k+2$, the sum
  \eqref{eq:Cpartial} is empty, and \eqref{eq:ck-split} gives directly
  $c_k(n)=T_{k+2}\,\alpha(t)\ge0$.
\end{itemize}
Therefore $c_k(n)\ge0$ for all $n\ge0$, and Theorem~\ref{thm:N2} follows from
\eqref{eq:ckgf}.
\end{proof}

\section*{Acknowledgments}

The author used Anthropic's Claude Fable 5.1 to generate the skeleton of the arguments presented here (based on the ideas and proof strategy used in the author's recent AI-free co-authored paper \cite{SS26}). After several rounds of edits the final form of the proofs took shape. We have followed closely the strategy used in \cite{SS26}. The final version of the manuscript was reviewed using OpenAI's GPT-6 Sol for any errors and redundancies. The author takes full responsibility for the contents of this paper.

\appendix

\section{Explicit polynomials for Theorem~\ref{thm:N2}}\label{app:N2}

The following expressions are the coefficients
$\beta_0,\dots,\beta_4$ defined in \eqref{eq:bern} (with $d=4$) of the lower bounds $p(u)$ on
$[0,L]$ of Cases~1--4 in the proof of Theorem~\ref{thm:N2}, as polynomials in the variables
$(\kappa,s)$ of \eqref{eq:subst}; for Case~1 they are printed in the variables $(\kappa,v)$,
where $s=v+1$. Every coefficient of every polynomial below is nonnegative.

\medskip

\footnotesize\input{appen-new}

\end{document}

%% file: appen-new.tex
\noindent\textbf{Case 1: $\beta_{0}$, in the variables $(\kappa,v)$ with $s=v+1$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} v^{3} + 184320 \kappa^{6} v^{2} + 196608 \kappa^{6} v + 61440 \kappa^{6} + 36864 \kappa^{5} v^{4} + 479232 \kappa^{5} v^{3}  \\
&\quad + 1689600 \kappa^{5} v^{2} + 2085888 \kappa^{5} v + 838656 \kappa^{5} + 9216 \kappa^{4} v^{5} + 241920 \kappa^{4} v^{4}  \\
&\quad + 1913856 \kappa^{4} v^{3} + 6308160 \kappa^{4} v^{2} + 8755392 \kappa^{4} v + 4128384 \kappa^{4} + 768 \kappa^{3} v^{6}  \\
&\quad + 42624 \kappa^{3} v^{5} + 623232 \kappa^{3} v^{4} + 3926304 \kappa^{3} v^{3} + 12362256 \kappa^{3} v^{2} + 18407616 \kappa^{3} v  \\
&\quad + 9390288 \kappa^{3} + 2304 \kappa^{2} v^{6} + 70272 \kappa^{2} v^{5} + 779616 \kappa^{2} v^{4} + 4386720 \kappa^{2} v^{3}  \\
&\quad + 13306944 \kappa^{2} v^{2} + 19691484 \kappa^{2} v + 10078140 \kappa^{2} + 2112 \kappa v^{6} + 49536 \kappa v^{5}  \\
&\quad + 490224 \kappa v^{4} + 2554776 \kappa v^{3} + 7033218 \kappa v^{2} + 9245076 \kappa v + 4370154 \kappa + 696 v^{6}  \\
&\quad + 15240 v^{5} + 132888 v^{4} + 558161 v^{3} + 1139085 v^{2} + 1011874 v + 340398
\end{align*}

\noindent\textbf{Case 1: $\beta_{1}$, in the variables $(\kappa,v)$ with $s=v+1$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} v^{3} + 202752 \kappa^{6} v^{2} + 242688 \kappa^{6} v + 89088 \kappa^{6} + 36864 \kappa^{5} v^{4} + 497664 \kappa^{5} v^{3}  \\
&\quad + 1867008 \kappa^{5} v^{2} + 2511744 \kappa^{5} v + 1105536 \kappa^{5} + 9216 \kappa^{4} v^{5} + 247680 \kappa^{4} v^{4}  \\
&\quad + 2033664 \kappa^{4} v^{3} + 7021536 \kappa^{4} v^{2} + 10313568 \kappa^{4} v + 5087232 \kappa^{4} + 768 \kappa^{3} v^{6}  \\
&\quad + 43200 \kappa^{3} v^{5} + 649728 \kappa^{3} v^{4} + 4240272 \kappa^{3} v^{3} + 13814640 \kappa^{3} v^{2} + 21166992 \kappa^{3} v  \\
&\quad + 11021328 \kappa^{3} + 2304 \kappa^{2} v^{6} + 72000 \kappa^{2} v^{5} + 825984 \kappa^{2} v^{4} + 4779264 \kappa^{2} v^{3}  \\
&\quad + 14733480 \kappa^{2} v^{2} + 21998196 \kappa^{2} v + 11432220 \kappa^{2} + 2112 \kappa v^{6} + 51696 \kappa v^{5}  \\
&\quad + 523668 \kappa v^{4} + 2739708 \kappa v^{3} + 7520550 \kappa v^{2} + 9936240 \kappa v + 4871634 \kappa + 744 v^{6}  \\
&\quad + 16050 v^{5} + 135534 v^{4} + 550403 v^{3} + 1095855 v^{2} + 992110 v + 408222
\end{align*}

\noindent\textbf{Case 1: $\beta_{2}$, in the variables $(\kappa,v)$ with $s=v+1$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} v^{3} + 221184 \kappa^{6} v^{2} + 294912 \kappa^{6} v + 122880 \kappa^{6} + 36864 \kappa^{5} v^{4} + 516096 \kappa^{5} v^{3}  \\
&\quad + 2052096 \kappa^{5} v^{2} + 2987520 \kappa^{5} v + 1414656 \kappa^{5} + 9216 \kappa^{4} v^{5} + 253440 \kappa^{4} v^{4}  \\
&\quad + 2156544 \kappa^{4} v^{3} + 7777920 \kappa^{4} v^{2} + 12012096 \kappa^{4} v + 6164096 \kappa^{4} + 768 \kappa^{3} v^{6}  \\
&\quad + 43776 \kappa^{3} v^{5} + 676608 \kappa^{3} v^{4} + 4564416 \kappa^{3} v^{3} + 15328368 \kappa^{3} v^{2} + 24086944 \kappa^{3} v  \\
&\quad + 12840592 \kappa^{3} + 2304 \kappa^{2} v^{6} + 73728 \kappa^{2} v^{5} + 872064 \kappa^{2} v^{4} + 5164416 \kappa^{2} v^{3}  \\
&\quad + 16139664 \kappa^{2} v^{2} + 24372492 \kappa^{2} v + 12999132 \kappa^{2} + 2112 \kappa v^{6} + 53568 \kappa v^{5}  \\
&\quad + 550608 \kappa v^{4} + 2884336 \kappa v^{3} + 7928610 \kappa v^{2} + 10657356 \kappa v + 5545050 \kappa + 768 v^{6}  \\
&\quad + 16104 v^{5} + 131492 v^{4} + 519037 v^{3} + 1027137 v^{2} + 1005718 v + 543654
\end{align*}

\noindent\textbf{Case 1: $\beta_{3}$, in the variables $(\kappa,v)$ with $s=v+1$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} v^{3} + 239616 \kappa^{6} v^{2} + 353280 \kappa^{6} v + 162816 \kappa^{6} + 36864 \kappa^{5} v^{4} + 534528 \kappa^{5} v^{3}  \\
&\quad + 2244864 \kappa^{5} v^{2} + 3510912 \kappa^{5} v + 1771392 \kappa^{5} + 9216 \kappa^{4} v^{5} + 259200 \kappa^{4} v^{4}  \\
&\quad + 2282496 \kappa^{4} v^{3} + 8572704 \kappa^{4} v^{2} + 13849440 \kappa^{4} v + 7404288 \kappa^{4} + 768 \kappa^{3} v^{6}  \\
&\quad + 44352 \kappa^{3} v^{5} + 703872 \kappa^{3} v^{4} + 4895088 \kappa^{3} v^{3} + 16893264 \kappa^{3} v^{2} + 27219696 \kappa^{3} v  \\
&\quad + 14998992 \kappa^{3} + 2304 \kappa^{2} v^{6} + 75456 \kappa^{2} v^{5} + 916416 \kappa^{2} v^{4} + 5535072 \kappa^{2} v^{3}  \\
&\quad + 17548824 \kappa^{2} v^{2} + 26992356 \kappa^{2} v + 15027708 \kappa^{2} + 2112 \kappa v^{6} + 54864 \kappa v^{5}  \\
&\quad + 569124 \kappa v^{4} + 2994180 \kappa v^{3} + 8333862 \kappa v^{2} + 11627448 \kappa v + 6593874 \kappa + 744 v^{6}  \\
&\quad + 15210 v^{5} + 121386 v^{4} + 476015 v^{3} + 984123 v^{2} + 1147306 v + 812790
\end{align*}

\noindent\textbf{Case 1: $\beta_{4}$, in the variables $(\kappa,v)$ with $s=v+1$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} v^{3} + 258048 \kappa^{6} v^{2} + 417792 \kappa^{6} v + 211968 \kappa^{6} + 36864 \kappa^{5} v^{4} + 552960 \kappa^{5} v^{3}  \\
&\quad + 2445312 \kappa^{5} v^{2} + 4088832 \kappa^{5} v + 2210304 \kappa^{5} + 9216 \kappa^{4} v^{5} + 264960 \kappa^{4} v^{4}  \\
&\quad + 2411520 \kappa^{4} v^{3} + 9412800 \kappa^{4} v^{2} + 15897024 \kappa^{4} v + 8968320 \kappa^{4} + 768 \kappa^{3} v^{6}  \\
&\quad + 44928 \kappa^{3} v^{5} + 731520 \kappa^{3} v^{4} + 5236320 \kappa^{3} v^{3} + 18572112 \kappa^{3} v^{2} + 30847872 \kappa^{3} v  \\
&\quad + 17889360 \kappa^{3} + 2304 \kappa^{2} v^{6} + 77184 \kappa^{2} v^{5} + 960480 \kappa^{2} v^{4} + 5920608 \kappa^{2} v^{3}  \\
&\quad + 19157088 \kappa^{2} v^{2} + 30398652 \kappa^{2} v + 18051900 \kappa^{2} + 2112 \kappa v^{6} + 55872 \kappa v^{5}  \\
&\quad + 586416 \kappa v^{4} + 3132360 \kappa v^{3} + 8994210 \kappa v^{2} + 13350660 \kappa v + 8400426 \kappa + 696 v^{6}  \\
&\quad + 14088 v^{5} + 113040 v^{4} + 463529 v^{3} + 1089285 v^{2} + 1600906 v + 1328382
\end{align*}

\noindent\textbf{Case 2: $\beta_{0}$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} s^{3} + 184320 \kappa^{6} s^{2} + 196608 \kappa^{6} s + 46080 \kappa^{6} + 36864 \kappa^{5} s^{4} + 479232 \kappa^{5} s^{3}  \\
&\quad + 1689600 \kappa^{5} s^{2} + 2039808 \kappa^{5} s + 582144 \kappa^{5} + 9216 \kappa^{4} s^{5} + 241920 \kappa^{4} s^{4}  \\
&\quad + 1913856 \kappa^{4} s^{3} + 6250560 \kappa^{4} s^{2} + 8114112 \kappa^{4} s + 2944896 \kappa^{4} + 768 \kappa^{3} s^{6}  \\
&\quad + 42624 \kappa^{3} s^{5} + 623232 \kappa^{3} s^{4} + 3887904 \kappa^{3} s^{3} + 11720976 \kappa^{3} s^{2} + 16040640 \kappa^{3} s  \\
&\quad + 7616448 \kappa^{3} + 2304 \kappa^{2} s^{6} + 70272 \kappa^{2} s^{5} + 765216 \kappa^{2} s^{4} + 4066080 \kappa^{2} s^{3}  \\
&\quad + 11531712 \kappa^{2} s^{2} + 17030724 \kappa^{2} s + 10388052 \kappa^{2} + 2112 \kappa s^{6} + 46656 \kappa s^{5}  \\
&\quad + 410064 \kappa s^{4} + 1963032 \kappa s^{3} + 5702838 \kappa s^{2} + 9554988 \kappa s + 6878898 \kappa + 456 s^{6}  \\
&\quad + 7224 s^{5} + 58920 s^{4} + 336431 s^{3} + 1216563 s^{2} + 2266246 s + 1637982
\end{align*}

\noindent\textbf{Case 2: $\beta_{1}$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} s^{3} + 202752 \kappa^{6} s^{2} + 242688 \kappa^{6} s + 67584 \kappa^{6} + 36864 \kappa^{5} s^{4} + 497664 \kappa^{5} s^{3}  \\
&\quad + 1867008 \kappa^{5} s^{2} + 2447232 \kappa^{5} s + 824832 \kappa^{5} + 9216 \kappa^{4} s^{5} + 247680 \kappa^{4} s^{4}  \\
&\quad + 2033664 \kappa^{4} s^{3} + 6940896 \kappa^{4} s^{2} + 9611808 \kappa^{4} s + 4040256 \kappa^{4} + 768 \kappa^{3} s^{6}  \\
&\quad + 43200 \kappa^{3} s^{5} + 649728 \kappa^{3} s^{4} + 4186512 \kappa^{3} s^{3} + 13112880 \kappa^{3} s^{2} + 19073040 \kappa^{3} s  \\
&\quad + 10116384 \kappa^{3} + 2304 \kappa^{2} s^{6} + 72000 \kappa^{2} s^{5} + 805824 \kappa^{2} s^{4} + 4428384 \kappa^{2} s^{3}  \\
&\quad + 13163016 \kappa^{2} s^{2} + 20640780 \kappa^{2} s + 13396068 \kappa^{2} + 2112 \kappa s^{6} + 47664 \kappa s^{5}  \\
&\quad + 435948 \kappa s^{4} + 2216220 \kappa s^{3} + 6841842 \kappa s^{2} + 11900088 \kappa s + 8652474 \kappa + 408 s^{6}  \\
&\quad + 7278 s^{5} + 70098 s^{4} + 437285 s^{3} + 1586817 s^{2} + 2882530 s + 2020302
\end{align*}

\noindent\textbf{Case 2: $\beta_{2}$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} s^{3} + 221184 \kappa^{6} s^{2} + 294912 \kappa^{6} s + 98304 \kappa^{6} + 36864 \kappa^{5} s^{4} + 516096 \kappa^{5} s^{3}  \\
&\quad + 2052096 \kappa^{5} s^{2} + 2913792 \kappa^{5} s + 1158144 \kappa^{5} + 9216 \kappa^{4} s^{5} + 253440 \kappa^{4} s^{4}  \\
&\quad + 2156544 \kappa^{4} s^{3} + 7685760 \kappa^{4} s^{2} + 11370816 \kappa^{4} s + 5476864 \kappa^{4} + 768 \kappa^{3} s^{6}  \\
&\quad + 43776 \kappa^{3} s^{5} + 676608 \kappa^{3} s^{4} + 4502976 \kappa^{3} s^{3} + 14687088 \kappa^{3} s^{2} + 22712480 \kappa^{3} s  \\
&\quad + 13239872 \kappa^{3} + 2304 \kappa^{2} s^{6} + 73728 \kappa^{2} s^{5} + 849024 \kappa^{2} s^{4} + 4843776 \kappa^{2} s^{3}  \\
&\quad + 15108816 \kappa^{2} s^{2} + 24971412 \kappa^{2} s + 16961940 \kappa^{2} + 2112 \kappa s^{6} + 48960 \kappa s^{5}  \\
&\quad + 470448 \kappa s^{4} + 2540720 \kappa s^{3} + 8228070 \kappa s^{2} + 14620164 \kappa s + 10623474 \kappa + 384 s^{6}  \\
&\quad + 8088 s^{5} + 88540 s^{4} + 568947 s^{3} + 2017839 s^{2} + 3544930 s + 2403702
\end{align*}

\noindent\textbf{Case 2: $\beta_{3}$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} s^{3} + 239616 \kappa^{6} s^{2} + 353280 \kappa^{6} s + 141312 \kappa^{6} + 36864 \kappa^{5} s^{4} + 534528 \kappa^{5} s^{3}  \\
&\quad + 2244864 \kappa^{5} s^{2} + 3446400 \kappa^{5} s + 1599744 \kappa^{5} + 9216 \kappa^{4} s^{5} + 259200 \kappa^{4} s^{4}  \\
&\quad + 2282496 \kappa^{4} s^{3} + 8492064 \kappa^{4} s^{2} + 13420320 \kappa^{4} s + 7280064 \kappa^{4} + 768 \kappa^{3} s^{6}  \\
&\quad + 44352 \kappa^{3} s^{5} + 703872 \kappa^{3} s^{4} + 4841328 \kappa^{3} s^{3} + 16464144 \kappa^{3} s^{2} + 26971248 \kappa^{3} s  \\
&\quad + 16948896 \kappa^{3} + 2304 \kappa^{2} s^{6} + 75456 \kappa^{2} s^{5} + 896256 \kappa^{2} s^{4} + 5320512 \kappa^{2} s^{3}  \\
&\quad + 17362488 \kappa^{2} s^{2} + 29917212 \kappa^{2} s + 20935332 \kappa^{2} + 2112 \kappa s^{6} + 50832 \kappa s^{5}  \\
&\quad + 515484 \kappa s^{4} + 2932068 \kappa s^{3} + 9796290 \kappa s^{2} + 17535072 \kappa s + 12632490 \kappa + 408 s^{6}  \\
&\quad + 9846 s^{5} + 113622 s^{4} + 719753 s^{3} + 2461029 s^{2} + 4166614 s + 2729862
\end{align*}

\noindent\textbf{Case 2: $\beta_{4}$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} s^{3} + 258048 \kappa^{6} s^{2} + 417792 \kappa^{6} s + 196608 \kappa^{6} + 36864 \kappa^{5} s^{4} + 552960 \kappa^{5} s^{3}  \\
&\quad + 2445312 \kappa^{5} s^{2} + 4042752 \kappa^{5} s + 2138112 \kappa^{5} + 9216 \kappa^{4} s^{5} + 264960 \kappa^{4} s^{4}  \\
&\quad + 2411520 \kappa^{4} s^{3} + 9355200 \kappa^{4} s^{2} + 15716544 \kappa^{4} s + 9360000 \kappa^{4} + 768 \kappa^{3} s^{6}  \\
&\quad + 44928 \kappa^{3} s^{5} + 731520 \kappa^{3} s^{4} + 5197920 \kappa^{3} s^{3} + 18391632 \kappa^{3} s^{2} + 31631232 \kappa^{3} s  \\
&\quad + 20963520 \kappa^{3} + 2304 \kappa^{2} s^{6} + 77184 \kappa^{2} s^{5} + 946080 \kappa^{2} s^{4} + 5830368 \kappa^{2} s^{3}  \\
&\quad + 19744608 \kappa^{2} s^{2} + 35009892 \kappa^{2} s + 24880788 \kappa^{2} + 2112 \kappa s^{6} + 52992 \kappa s^{5}  \\
&\quad + 563856 \kappa s^{4} + 3328200 \kappa s^{3} + 11299830 \kappa s^{2} + 20179548 \kappa s + 14341266 \kappa + 456 s^{6}  \\
&\quad + 11832 s^{5} + 137520 s^{4} + 847799 s^{3} + 2796507 s^{2} + 4571326 s + 2893806
\end{align*}

\noindent\textbf{Case 3: $\beta_{0}$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} s^{3} + 110592 \kappa^{6} s^{2} + 49152 \kappa^{6} s + 3072 \kappa^{6} + 36864 \kappa^{5} s^{4} + 405504 \kappa^{5} s^{3}  \\
&\quad + 1026048 \kappa^{5} s^{2} + 737280 \kappa^{5} s + 53760 \kappa^{5} + 9216 \kappa^{4} s^{5} + 218880 \kappa^{4} s^{4} + 1453056 \kappa^{4} s^{3}  \\
&\quad + 3788736 \kappa^{4} s^{2} + 3497664 \kappa^{4} s + 369408 \kappa^{4} + 768 \kappa^{3} s^{6} + 40320 \kappa^{3} s^{5} + 519552 \kappa^{3} s^{4}  \\
&\quad + 2784480 \kappa^{3} s^{3} + 7088208 \kappa^{3} s^{2} + 7223808 \kappa^{3} s + 1269120 \kappa^{3} + 2304 \kappa^{2} s^{6}  \\
&\quad + 63360 \kappa^{2} s^{5} + 612576 \kappa^{2} s^{4} + 2863968 \kappa^{2} s^{3} + 6709728 \kappa^{2} s^{2} + 6974148 \kappa^{2} s  \\
&\quad + 2124468 \kappa^{2} + 2112 \kappa s^{6} + 43200 \kappa s^{5} + 340944 \kappa s^{4} + 1325928 \kappa s^{3} + 2710374 \kappa s^{2}  \\
&\quad + 2965020 \kappa s + 1639170 \kappa + 696 s^{6} + 9816 s^{5} + 51528 s^{4} + 134399 s^{3} + 249555 s^{2}  \\
&\quad + 441334 s + 465102
\end{align*}

\noindent\textbf{Case 3: $\beta_{1}$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} s^{3} + 129024 \kappa^{6} s^{2} + 76800 \kappa^{6} s + 6144 \kappa^{6} + 36864 \kappa^{5} s^{4} + 423936 \kappa^{5} s^{3}  \\
&\quad + 1175808 \kappa^{5} s^{2} + 981120 \kappa^{5} s + 99840 \kappa^{5} + 9216 \kappa^{4} s^{5} + 224640 \kappa^{4} s^{4} + 1561344 \kappa^{4} s^{3}  \\
&\quad + 4308000 \kappa^{4} s^{2} + 4304640 \kappa^{4} s + 638016 \kappa^{4} + 768 \kappa^{3} s^{6} + 40896 \kappa^{3} s^{5} + 544608 \kappa^{3} s^{4}  \\
&\quad + 3031536 \kappa^{3} s^{3} + 7983864 \kappa^{3} s^{2} + 8603448 \kappa^{3} s + 2010720 \kappa^{3} + 2304 \kappa^{2} s^{6}  \\
&\quad + 65088 \kappa^{2} s^{5} + 648864 \kappa^{2} s^{4} + 3105696 \kappa^{2} s^{3} + 7502520 \kappa^{2} s^{2} + 8373228 \kappa^{2} s  \\
&\quad + 3171468 \kappa^{2} + 2112 \kappa s^{6} + 44208 \kappa s^{5} + 353388 \kappa s^{4} + 1411932 \kappa s^{3} + 3091344 \kappa s^{2}  \\
&\quad + 3827370 \kappa s + 2372670 \kappa + 648 s^{6} + 8922 s^{5} + 47649 s^{4} + 143849 s^{3} + 354930 s^{2}  \\
&\quad + 696334 s + 667602
\end{align*}

\noindent\textbf{Case 3: $\beta_{2}$ (multiplied by $15120$):}
\begin{align*}
&12288 \kappa^{6} s^{3} + 36864 \kappa^{6} s^{2} + 27648 \kappa^{6} s + 3072 \kappa^{6} + 9216 \kappa^{5} s^{4} + 110592 \kappa^{5} s^{3}  \\
&\quad + 333312 \kappa^{5} s^{2} + 316800 \kappa^{5} s + 46080 \kappa^{5} + 2304 \kappa^{4} s^{5} + 57600 \kappa^{4} s^{4} + 418176 \kappa^{4} s^{3}  \\
&\quad + 1216416 \kappa^{4} s^{2} + 1314816 \kappa^{4} s + 268608 \kappa^{4} + 192 \kappa^{3} s^{6} + 10368 \kappa^{3} s^{5} + 142512 \kappa^{3} s^{4}  \\
&\quad + 822000 \kappa^{3} s^{3} + 2243544 \kappa^{3} s^{2} + 2577240 \kappa^{3} s + 777600 \kappa^{3} + 576 \kappa^{2} s^{6} + 16704 \kappa^{2} s^{5}  \\
&\quad + 171216 \kappa^{2} s^{4} + 841152 \kappa^{2} s^{3} + 2112504 \kappa^{2} s^{2} + 2552232 \kappa^{2} s + 1156392 \kappa^{2} + 528 \kappa s^{6}  \\
&\quad + 11232 \kappa s^{5} + 91512 \kappa s^{4} + 381180 \kappa s^{3} + 905286 \kappa s^{2} + 1251030 \kappa s + 835980 \kappa + 144 s^{6}  \\
&\quad + 1986 s^{5} + 11433 s^{4} + 42686 s^{3} + 129795 s^{2} + 260896 s + 231588
\end{align*}

\noindent\textbf{Case 3: $\beta_{3}$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} s^{3} + 165888 \kappa^{6} s^{2} + 150528 \kappa^{6} s + 24576 \kappa^{6} + 36864 \kappa^{5} s^{4} + 460800 \kappa^{5} s^{3}  \\
&\quad + 1498368 \kappa^{5} s^{2} + 1602432 \kappa^{5} s + 330240 \kappa^{5} + 9216 \kappa^{4} s^{5} + 236160 \kappa^{4} s^{4}  \\
&\quad + 1787136 \kappa^{4} s^{3} + 5468640 \kappa^{4} s^{2} + 6405888 \kappa^{4} s + 1750464 \kappa^{4} + 768 \kappa^{3} s^{6}  \\
&\quad + 42048 \kappa^{3} s^{5} + 595872 \kappa^{3} s^{4} + 3557904 \kappa^{3} s^{3} + 10095720 \kappa^{3} s^{2} + 12453768 \kappa^{3} s  \\
&\quad + 4687200 \kappa^{3} + 2304 \kappa^{2} s^{6} + 68544 \kappa^{2} s^{5} + 722016 \kappa^{2} s^{4} + 3657120 \kappa^{2} s^{3}  \\
&\quad + 9624360 \kappa^{2} s^{2} + 12625788 \kappa^{2} s + 6597468 \kappa^{2} + 2112 \kappa s^{6} + 45648 \kappa s^{5} + 382884 \kappa s^{4}  \\
&\quad + 1686372 \kappa s^{3} + 4362684 \kappa s^{2} + 6587070 \kappa s + 4607670 \kappa + 504 s^{6} + 7278 s^{5} + 48471 s^{4}  \\
&\quad + 224909 s^{3} + 762780 s^{2} + 1506334 s + 1252602
\end{align*}

\noindent\textbf{Case 3: $\beta_{4}$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} s^{3} + 184320 \kappa^{6} s^{2} + 196608 \kappa^{6} s + 46080 \kappa^{6} + 36864 \kappa^{5} s^{4} + 479232 \kappa^{5} s^{3}  \\
&\quad + 1671168 \kappa^{5} s^{2} + 1993728 \kappa^{5} s + 560640 \kappa^{5} + 9216 \kappa^{4} s^{5} + 241920 \kappa^{4} s^{4}  \\
&\quad + 1904640 \kappa^{4} s^{3} + 6123840 \kappa^{4} s^{2} + 7788864 \kappa^{4} s + 2737920 \kappa^{4} + 768 \kappa^{3} s^{6}  \\
&\quad + 42624 \kappa^{3} s^{5} + 622080 \kappa^{3} s^{4} + 3845280 \kappa^{3} s^{3} + 11385072 \kappa^{3} s^{2} + 15151296 \kappa^{3} s  \\
&\quad + 6860160 \kappa^{3} + 2304 \kappa^{2} s^{6} + 70272 \kappa^{2} s^{5} + 761760 \kappa^{2} s^{4} + 3999648 \kappa^{2} s^{3}  \\
&\quad + 11097696 \kappa^{2} s^{2} + 15768348 \kappa^{2} s + 9197868 \kappa^{2} + 2112 \kappa s^{6} + 46656 \kappa s^{5} + 407856 \kappa s^{4}  \\
&\quad + 1918968 \kappa s^{3} + 5378874 \kappa s^{2} + 8668020 \kappa s + 6218670 \kappa + 456 s^{6} + 7320 s^{5} + 58560 s^{4}  \\
&\quad + 316169 s^{3} + 1106205 s^{2} + 2107834 s + 1657602
\end{align*}

\noindent\textbf{Case 4: $\beta_{0}$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} s^{3} + 258048 \kappa^{6} s^{2} + 417792 \kappa^{6} s + 196608 \kappa^{6} + 36864 \kappa^{5} s^{4} + 552960 \kappa^{5} s^{3}  \\
&\quad + 2463744 \kappa^{5} s^{2} + 4107264 \kappa^{5} s + 2193408 \kappa^{5} + 9216 \kappa^{4} s^{5} + 264960 \kappa^{4} s^{4}  \\
&\quad + 2420736 \kappa^{4} s^{3} + 9495744 \kappa^{4} s^{2} + 16190784 \kappa^{4} s + 9820032 \kappa^{4} + 768 \kappa^{3} s^{6}  \\
&\quad + 44928 \kappa^{3} s^{5} + 732672 \kappa^{3} s^{4} + 5242848 \kappa^{3} s^{3} + 18808560 \kappa^{3} s^{2} + 33004224 \kappa^{3} s  \\
&\quad + 22382784 \kappa^{3} + 2304 \kappa^{2} s^{6} + 77184 \kappa^{2} s^{5} + 949536 \kappa^{2} s^{4} + 5911392 \kappa^{2} s^{3}  \\
&\quad + 20369856 \kappa^{2} s^{2} + 36951228 \kappa^{2} s + 26844024 \kappa^{2} + 2112 \kappa s^{6} + 52992 \kappa s^{5}  \\
&\quad + 567984 \kappa s^{4} + 3405480 \kappa s^{3} + 11789898 \kappa s^{2} + 21449472 \kappa s + 15456024 \kappa + 456 s^{6}  \\
&\quad + 11928 s^{5} + 141240 s^{4} + 884657 s^{3} + 2943888 s^{2} + 4817647 s + 3029670
\end{align*}

\noindent\textbf{Case 4: $\beta_{1}$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} s^{3} + 276480 \kappa^{6} s^{2} + 482304 \kappa^{6} s + 251904 \kappa^{6} + 36864 \kappa^{5} s^{4} + 571392 \kappa^{5} s^{3}  \\
&\quad + 2668800 \kappa^{5} s^{2} + 4724352 \kappa^{5} s + 2754816 \kappa^{5} + 9216 \kappa^{4} s^{5} + 270720 \kappa^{4} s^{4}  \\
&\quad + 2552064 \kappa^{4} s^{3} + 10397472 \kappa^{4} s^{2} + 18642432 \kappa^{4} s + 12074880 \kappa^{4} + 768 \kappa^{3} s^{6}  \\
&\quad + 45504 \kappa^{3} s^{5} + 760608 \kappa^{3} s^{4} + 5611248 \kappa^{3} s^{3} + 20859720 \kappa^{3} s^{2} + 38111352 \kappa^{3} s  \\
&\quad + 26911056 \kappa^{3} + 2304 \kappa^{2} s^{6} + 78912 \kappa^{2} s^{5} + 1000224 \kappa^{2} s^{4} + 6444672 \kappa^{2} s^{3}  \\
&\quad + 22941768 \kappa^{2} s^{2} + 42672900 \kappa^{2} s + 31510248 \kappa^{2} + 2112 \kappa s^{6} + 55152 \kappa s^{5}  \\
&\quad + 617748 \kappa s^{4} + 3824316 \kappa s^{3} + 13442640 \kappa s^{2} + 24534198 \kappa s + 17638092 \kappa + 504 s^{6}  \\
&\quad + 13974 s^{5} + 166293 s^{4} + 1023527 s^{3} + 3331581 s^{2} + 5344369 s + 3304854
\end{align*}

\noindent\textbf{Case 4: $\beta_{2}$ (multiplied by $15120$):}
\begin{align*}
&12288 \kappa^{6} s^{3} + 73728 \kappa^{6} s^{2} + 138240 \kappa^{6} s + 79872 \kappa^{6} + 9216 \kappa^{5} s^{4} + 147456 \kappa^{5} s^{3}  \\
&\quad + 720384 \kappa^{5} s^{2} + 1352064 \kappa^{5} s + 854784 \kappa^{5} + 2304 \kappa^{4} s^{5} + 69120 \kappa^{4} s^{4} + 671616 \kappa^{4} s^{3}  \\
&\quad + 2839584 \kappa^{4} s^{2} + 5341056 \kappa^{4} s + 3664512 \kappa^{4} + 192 \kappa^{3} s^{6} + 11520 \kappa^{3} s^{5} + 197232 \kappa^{3} s^{4}  \\
&\quad + 1499568 \kappa^{3} s^{3} + 5768136 \kappa^{3} s^{2} + 10926552 \kappa^{3} s + 7977744 \kappa^{3} + 576 \kappa^{2} s^{6}  \\
&\quad + 20160 \kappa^{2} s^{5} + 263376 \kappa^{2} s^{4} + 1753056 \kappa^{2} s^{3} + 6418824 \kappa^{2} s^{2} + 12178968 \kappa^{2} s  \\
&\quad + 9101328 \kappa^{2} + 528 \kappa s^{6} + 14400 \kappa s^{5} + 167712 \kappa s^{4} + 1063404 \kappa s^{3} + 3771354 \kappa s^{2}  \\
&\quad + 6881070 \kappa s + 4927572 \kappa + 144 s^{6} + 4062 s^{5} + 47685 s^{4} + 286694 s^{3} + 911109 s^{2}  \\
&\quad + 1430482 s + 867888
\end{align*}

\noindent\textbf{Case 4: $\beta_{3}$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} s^{3} + 313344 \kappa^{6} s^{2} + 629760 \kappa^{6} s + 399360 \kappa^{6} + 36864 \kappa^{5} s^{4} + 608256 \kappa^{5} s^{3}  \\
&\quad + 3101952 \kappa^{5} s^{2} + 6156672 \kappa^{5} s + 4181760 \kappa^{5} + 9216 \kappa^{4} s^{5} + 282240 \kappa^{4} s^{4}  \\
&\quad + 2823936 \kappa^{4} s^{3} + 12373728 \kappa^{4} s^{2} + 24327936 \kappa^{4} s + 17531520 \kappa^{4} + 768 \kappa^{3} s^{6}  \\
&\quad + 46656 \kappa^{3} s^{5} + 817632 \kappa^{3} s^{4} + 6400272 \kappa^{3} s^{3} + 25409304 \kappa^{3} s^{2} + 49665288 \kappa^{3} s  \\
&\quad + 37257264 \kappa^{3} + 2304 \kappa^{2} s^{6} + 82368 \kappa^{2} s^{5} + 1107936 \kappa^{2} s^{4} + 7593024 \kappa^{2} s^{3}  \\
&\quad + 28458840 \kappa^{2} s^{2} + 54826452 \kappa^{2} s + 41323080 \kappa^{2} + 2112 \kappa s^{6} + 60048 \kappa s^{5}  \\
&\quad + 721884 \kappa s^{4} + 4653636 \kappa s^{3} + 16575252 \kappa s^{2} + 30169482 \kappa s + 21503268 \kappa + 648 s^{6}  \\
&\quad + 18210 s^{5} + 209547 s^{4} + 1229651 s^{3} + 3815043 s^{2} + 5854333 s + 3474198
\end{align*}

\noindent\textbf{Case 4: $\beta_{4}$ (multiplied by $60480$):}
\begin{align*}
&49152 \kappa^{6} s^{3} + 331776 \kappa^{6} s^{2} + 712704 \kappa^{6} s + 491520 \kappa^{6} + 36864 \kappa^{5} s^{4} + 626688 \kappa^{5} s^{3}  \\
&\quad + 3330048 \kappa^{5} s^{2} + 6967296 \kappa^{5} s + 5038080 \kappa^{5} + 9216 \kappa^{4} s^{5} + 288000 \kappa^{4} s^{4}  \\
&\quad + 2964480 \kappa^{4} s^{3} + 13439040 \kappa^{4} s^{2} + 27505344 \kappa^{4} s + 20657280 \kappa^{4} + 768 \kappa^{3} s^{6}  \\
&\quad + 47232 \kappa^{3} s^{5} + 846720 \kappa^{3} s^{4} + 6813600 \kappa^{3} s^{3} + 27832272 \kappa^{3} s^{2} + 55865088 \kappa^{3} s  \\
&\quad + 42824640 \kappa^{3} + 2304 \kappa^{2} s^{6} + 84096 \kappa^{2} s^{5} + 1162080 \kappa^{2} s^{4} + 8166048 \kappa^{2} s^{3}  \\
&\quad + 31180800 \kappa^{2} s^{2} + 60750948 \kappa^{2} s + 46057416 \kappa^{2} + 2112 \kappa s^{6} + 62208 \kappa s^{5}  \\
&\quad + 765456 \kappa s^{4} + 4984632 \kappa s^{3} + 17769174 \kappa s^{2} + 32219568 \kappa s + 22847688 \kappa + 696 s^{6}  \\
&\quad + 19320 s^{5} + 217680 s^{4} + 1247399 s^{3} + 3775992 s^{2} + 5645593 s + 3257226
\end{align*}